\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.16in,top=1.05in,bottom=1.04in,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,xcolor}
\usepackage{hyperref,bookmark}
\definecolor{accent}{HTML}{005D60}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Monotone rotations for ellipsoid intersections and invariant matrix probes},
 pdfauthor={Joshua Nunley},
 pdfkeywords={ellipsoids, concordance, adjoint orbit, quadratic forms, supermodularity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\orb}{\mathcal O}
\newcommand{\fro}[1]{\left\|#1\right\|_{\mathrm F}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-2.2em}\bfseries Monotone rotations for ellipsoid intersections\\ and invariant matrix probes}
\author{Joshua Nunley}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
Given two centered ellipsoids, can one rotate the second from any initial
orientation to an optimal one without ever decreasing the intersection
probability, simultaneously for all dilations and all radial laws?
We construct such a path in both directions. The endpoint bounds for
vectors follow from a theorem of Schechtman, Schlumprecht and Zinn.
Our path comparison applies more generally to two linear measurements
of the same orthogonally or unitarily invariant random matrix.
For bounded probes, the gradient of the trace pairing in the induced
metric gives a nonnegative derivative for every smooth supermodular
expectation at once.
We also classify all extremizers for a single pair of Gaussian thresholds,
including the noncommuting optimizers that arise from containment.
\end{abstract}

\section{A path through an arbitrary orientation}

Write $E_A(u)=\{x\in\R^d:x^\top A x\le u\}$ for $A$ positive
semidefinite. Fix $A$ and the spectrum of $B$, counting multiplicities
and including zeros. When one rotates $B$, a placement optimal for
one pair of thresholds $u,v$ might appear to require a sacrifice at
another. In fact there is a single continuous rotation along which
\begin{equation}\label{eq:question}
 \nu\big(E_A(u)\cap E_{B}(v)\big)
\end{equation}
moves monotonically from its minimum to its maximum for every $u,v$
and every rotationally invariant probability measure $\nu$. The rotation
can be required to pass through any prescribed placement. The axes
are oppositely ordered at the start and similarly ordered at the end.

Here and below, similar order means that in a common orthonormal
eigenbasis the lists of eigenvalues can both be made nonincreasing.
Opposite order means that the first can be made nonincreasing and the
second nondecreasing. We allow arbitrary ordering within ties.

\paragraph{The known endpoints.}
Schechtman, Schlumprecht and Zinn \cite[Theorem~6]{SSZ} proved that a
minimum for two centered ellipsoids under a rotation-invariant measure
is attained at some common-axis permutation. We explain why this
already implies \emph{both} ordered endpoint bounds for \eqref{eq:question}.
On a fixed nonzero sphere we may add multiples of the identity to the
matrices and adjust the thresholds by the corresponding constants.
This makes both forms positive definite and both thresholds positive,
even for initially indefinite forms. At a common-axis placement, exchange
two squared coordinates, which are exchangeable. Of the two pairings of
the resulting first and second scores, matching large with large gives
at least as many simultaneous lower events as matching large with small.
Indeed the two lower indicators are ordered in the same direction in the
first pairing. Averaging and swapping inversions identifies opposite
order as a minimizing permutation. Next minimize the probability of
$X\le u$, $-Y\le-v-\epsilon$, where $X,Y$ are the two scores.
Letting $\epsilon\downarrow0$ and subtracting from $\Prob(X\le u)$
gives the maximum in similar order. This argument respects atoms.
The order is independent of the radius, so mixing the sphere laws
gives the result, with the origin contributing a constant.

The same argument covers the endpoint comparisons for matrix probes
$Z=GG^*$ when
the entries of a $d\times m$ matrix $G$, stacked by columns, have a
radial joint law. Indeed $\tr(AGG^*)$ then uses the matrix
$I_m\otimes A$, and likewise for $B$. Both sorted placements can
be realized by the same rotation in every copy. For a complex matrix,
passing to real coordinates doubles each multiplicity. This includes
Gaussian samples. Conditioning on a prescribed spectrum of $GG^*$
can destroy the radial symmetry of the stacked vector.

For a standard Gaussian, the lower product bound also follows from
Gaussian correlation \cite{SSZ,Royen,LM}. Independence attains that
bound if the ranges can be placed orthogonally. We ask for a path
through \emph{each intermediate placement}, for a comparison valid
on individual matrix orbits, and for all equality cases at one fixed
threshold pair.

\subsection{Simultaneous comparison}

Let $\F=\R$ or $\C$ and let $\mathcal H_d$ be the real inner product
space of self-adjoint $d\times d$ matrices over $\F$, with
$\ip{A}{B}=\tr(AB)$. Let $\orb(B)=\{UBU^*:U^*U=I\}$.
A random $Z\in\mathcal H_d$ is invariant if $UZU^*$ has the law of $Z$
for every such $U$. Set
\[
 X=\ip{A}{Z},\qquad Y_C=\ip{C}{Z}\quad(C\in\orb(B)).
\]
Both marginal laws are fixed. For example, if $Z$ is the projection
onto a uniform random subspace, $X$ is the sum of the quadratic
measurements along an orthonormal basis of that subspace. These
measurements need not be independent.

\begin{theorem}[Monotone path]\label{th:path}
For any $A,B\in\mathcal H_d$ there is a continuous rectifiable
path $C(t)\in\orb(B)$, $-1\le t\le1$, with $C(0)=B$,
$C(-1)$ oppositely ordered to $A$ and $C(1)$ similarly ordered.
For every invariant $Z$ and every $u,v\in\R$, both
\[
 \Prob(X\le u,\ Y_{C(t)}\le v)
 \quad\text{and}\quad
 \Prob(X>u,\ Y_{C(t)}>v)
\]
are nondecreasing in $t$. The same path works for all probes and
thresholds. No moment condition is needed.

If $Z$ is bounded and $f\in C^2(\R^2)$ has $f_{xy}\ge0$ on the
rectangle of possible scores, $\E f(X,Y_{C(t)})$ is nondecreasing.
When $f_{xy}>0$ there and $Z$ is nonscalar with positive probability,
the increase is strict between distinct points of the path.
\end{theorem}

A continuous rotation realizing the path can be chosen to equal the
identity at $t=0$. Indeed the orbit map admits local continuous
sections, obtained by projecting reference bases onto nearby spectral
subspaces and orthonormalizing. Subdivide at these neighborhoods and
match successive lifts by constant elements of the stabilizer.
For real matrices the lift stays in the special orthogonal group by
continuity. Taking $Z=gg^*$ gives \eqref{eq:question} in the real
case and its Hermitian counterpart in the complex case.

The order on the bivariate laws is concordance order
\cite{Tchen}. Our proof uses the gradient of a linear height on a
matrix orbit in the \emph{induced} metric. This flow is described by
Bloch and Karp \cite[Proposition~5.27 in the preprint]{BK}.
It differs in general from the classical double-bracket sorting
flow \cite{Brockett}. Schechtman, Schlumprecht and Zinn already use
plane variations of a smoothed objective and sign symmetry to force
common axes at a minimum \cite[proof of Theorem~6]{SSZ}. Here one
direction at each placement works simultaneously for an entire family
of objectives and probe laws. We give the calculation, the joining
of paths at stationary points and the nonsmooth equality argument.

\section{One direction for all probes}\label{sec:flow}

For $C\in\orb(B)$ let $P_j$ denote the spectral projections onto its
distinct eigenspaces. Write
\begin{equation}\label{eq:H}
 D=\sum_j P_j A P_j,\qquad H(C)=A-D .
\end{equation}
The space tangent to the orbit consists of the self-adjoint matrices
with zero diagonal blocks in this decomposition. In an eigenbasis of
$C$ with eigenvalues $c_i$, such a matrix $H$ equals $[K,C]$ with
$K_{ij}=H_{ij}/(c_j-c_i)$ for $c_i\ne c_j$ and zero otherwise.
Here $K^*=-K$. Conversely, differentiating unitary conjugation gives
exactly these commutators. Thus $H(C)$ is the orthogonal projection
of $A$ onto the tangent space. The projections $P_j$ are polynomials
in $C$ on this fixed orbit, so $H$ is smooth even with multiplicities.

\begin{lemma}[Common ascent]\label{lem:ascent}
For bounded invariant $Z$, the directional derivative of
$F(C)=\E f(X,Y_C)$ along $H(C)$ is nonnegative under the hypotheses
of Theorem~\ref{th:path}. Under the strict hypotheses it is positive
at every noncommuting pair $A,C$.
\end{lemma}

\begin{proof}
Boundedness permits differentiation inside the expectation, giving
\begin{equation}\label{eq:deriv}
 dF_C(H)=\E\big[f_y(X,Y_C)\ip{H}{Z}\big].
\end{equation}
Choose an eigenbasis of $C$ diagonalizing $D$ within each block.
Independently of $Z$, conjugate it by a diagonal matrix $S$ of
independent uniform signs in the real case or independent uniform unit
phases in the complex case. This preserves its distribution.
Conditional on $Z$, the scores of $C,D$ are unchanged. Put
$V=\ip{H}{SZS^*}$ and $h(w)=f_y(\ip{D}{Z}+w,Y_C)$.
Then $\E_S V=0$, and the conditional expression in
\eqref{eq:deriv} is
\begin{equation}\label{eq:cov}
 \E_S[Vh(V)]=\tfrac12\E_{S,S'}[(V-V')(h(V)-h(V'))]\ge0,
\end{equation}
where $V'$ uses an independent copy of $S$. This uses
monotonicity of $h$ and is strict if $h$ is strictly increasing
and the conditional variance is positive.

Expanding in signs or phases gives respectively
\[
 \E_S V^2=4\sum_{i<j}H_{ij}^2Z_{ij}^2
 \quad\text{or}\quad
 \E_S V^2=2\sum_{i<j}|H_{ij} Z_{ji}|^2 .
\]
In the complex case only reversed ordered pairs survive averaging.
If one fixed off-diagonal entry of $Z$ vanished almost surely, then
by permutations all would. Rotating each pair of coordinates through
$\pi/4$ would then force the diagonal entries to agree almost surely.
Thus for a probe that is nonscalar with positive probability and
$H\ne0$, the variance is positive on a set of positive probability.
Finally $H=0$ is equivalent to $AC=CA$.
\end{proof}

The direction depends only on $A,C$. In particular the same symmetry
calculation works at every placement, even far from an extremum.

\subsection{Finishing a trajectory}

Finite length near a limit point is classical for analytic gradient
trajectories \cite{KMP}. We include a direct estimate for this orbit,
allowing critical sets of positive dimension.

\begin{lemma}\label{lem:limit}
The trajectory $\dot C=H(C)$ starting at $B$ has finite length for
positive and negative time. Its limits at both ends commute with $A$.
\end{lemma}

\begin{proof}
Compactness gives global existence. With $s(C)=\tr(AC)$,
\begin{equation}\label{eq:height}
 \frac{d}{dt}s(C(t))=\fro{H(C(t))}^2 .
\end{equation}
As $t\to+\infty$, the height tends to some $s_*$ and the right
side tends to zero, since it is integrable and uniformly continuous
by smoothness and compactness. The stationary case is immediate.
Otherwise $A$ has a minimum positive gap $\delta$ between distinct
eigenvalues.

In the basis of Lemma~\ref{lem:ascent}, write $D_{ii}=d_i$ and
$\epsilon=\fro{H}$. The residual $\|(A-d_i I)e_i\|=\|He_i\|$
is at most $\epsilon$. For $\epsilon<\delta/3$ there is a unique
distinct eigenvalue $\alpha_i$ of $A$ within $\epsilon$ of $d_i$.
Let $w_\alpha$ be the squared length of the projection of $e_i$ on
the $\alpha$-eigenspace of $A$. Since $d_i=\sum_\alpha w_\alpha\alpha$,
\[
 \sum_{\alpha\ne\alpha_i}w_\alpha
 \le \frac{4}{\delta^2}\|He_i\|^2,\qquad
 |d_i-\alpha_i|\le
 \frac{4\,\mathrm{diam}(\mathrm{spec}\,A)}{\delta^2}\|He_i\|^2 .
\]
It follows that $s(C)=\sum_i c_i d_i$ lies within $K\epsilon^2$
of $\sum_i c_i\alpha_i$, for a fixed $K>0$. The latter number
ranges over a finite set, so for all sufficiently large $t$ it
equals $s_*$. Thus $s_*-s(C)\le K\epsilon^2$. On a nonstationary
trajectory, \eqref{eq:height} gives
\[
 -\frac{d}{dt}\sqrt{s_*-s(C(t))}
 \ \ge\ \frac{\fro{\dot C(t)}}{2\sqrt K}.
\]
This proves finite length and convergence. The limit has $H=0$.
Replacing $A$ by $-A$ gives the other end.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:path}]
Run the trajectory forward to its limit. Its objective is
nondecreasing by Lemma~\ref{lem:ascent}. A commuting limit may still
be incorrectly ordered. In a common eigenbasis take a strict inversion
$a_i>a_j$, $c_i<c_j$. Rotate $C$ in this plane through angles
$0\le\theta\le\pi/2$, keeping $A$ fixed. For interior angles
$H(C)$ has support only on the off-diagonal of this pair in the
rotating basis. The tangent to the rotation is a multiple of $H(C)$,
and this multiple is positive because the height derivative is
\[
 2(a_i-a_j)(c_j-c_i)\sin\theta\cos\theta>0 .
\]
The endpoint exchanges the two entries. Repeating strict improvements
must terminate, since the heights at commuting placements form a finite
set. We have obtained similar order. Run the negative flow and use
the analogous downhill swaps to reach opposite order. Traverse this
latter path backwards, then take the uphill path. Compactify each
infinite time interval at its limit and reparametrize continuously.
The result has finite length. Lemma~\ref{lem:ascent} gives strictness
on every nonconstant flow segment and in the interior of each swap.

For bounded $Z$ take the product of the two smooth decreasing
functions
\[
 h_{k,u}(x)=\big(1+\exp(k(x-u)-\sqrt{k})\big)^{-1},
 \qquad h_{k,v}(y)=\big(1+\exp(k(y-v)-\sqrt{k})\big)^{-1}.
\]
Their product has positive mixed derivative. Bounded convergence gives
the lower event, including mass at the endpoints. For arbitrary $Z$,
first restrict its law to $\fro{Z}\le R$ and normalize whenever this
event has positive probability. The laws remain invariant and the
path is unchanged. Let $R\to\infty$. Fixed marginals give the joint
strict upper event by inclusion and exclusion.
\end{proof}

\begin{corollary}[Quantitative increments]\label{cor:quant}
Let $d\ge2$, $\E\fro Z^2<\infty$ and
$\kappa=\frac12\E(Z_{11}-Z_{22})^2$. For any two successive
placements $C_1,C_2$ in path order, set $\Delta=\tr(A(C_2-C_1))$.
If $f\in C^2(\R^2)$, $\lambda\le f_{xy}\le\Lambda$ on the score
rectangle and both expectations are absolutely finite, then
\begin{equation}\label{eq:quant}
 \lambda\kappa\Delta\le
 \E f(X,Y_{C_2})-\E f(X,Y_{C_1})
 \le\Lambda\kappa\Delta .
\end{equation}
In particular, $\kappa=2$ for $Z=gg^\top$ with standard real Gaussian $g$.
\end{corollary}

\begin{proof}
In an eigenbasis of $A$, the off-diagonal terms in $\E[XY_C]$
vanish by sign symmetry. The diagonal entries of $Z$ are exchangeable,
so
\[
 \E[XY_C]=\E[Z_{11}Z_{22}]\tr(A)\tr(C)+\kappa\tr(AC).
\]
Apply the theorem to $f-\lambda xy$ and $\Lambda xy-f$, using
the same truncation and absolute integrability. For the Gaussian
case use $\mathrm{Var}(g_1^2)=2$.
\end{proof}

For instance, let $Z$ project onto a uniformly random $r$-plane
with $1\le r<d$. The theorem compares the probabilities that both captured traces
exceed prescribed levels all along the path. When $2\le r\le d-2$,
$Z$ is not a scalar matrix plus a rank-one matrix. The scalar
product example $f(x,y)=xy$ attains equality in both sides of
\eqref{eq:quant} with $\lambda=\Lambda=1$.

\section{All extremizers at one threshold pair}\label{sec:eq}

In this section $A,B$ are real, nonzero and positive semidefinite.
For $u,v>0$ absorb the two thresholds into the matrices, writing
$A,B$ for the original matrices divided by $u,v$ respectively.
For $C\in\orb(B)$ put
\[
 p(C)=\Prob\{g^\top A g\le 1,\ g^\top Cg\le 1\}.
\]
Write $a_1\ge\cdots\ge a_d$, $b_1\ge\cdots\ge b_d$ for the
\emph{rescaled} eigenvalues. Say that two matrices are comparable if
one dominates the other in the positive semidefinite order.

\begin{theorem}[Individual thresholds]\label{th:eq}
Let $g$ be standard Gaussian in $\R^d$ or, more generally, rotationally
invariant with radial law charging every nonempty open interval in
$(0,\infty)$.
\begin{enumerate}
\item If the two lists are coordinatewise comparable, the maximizers of
$p$ are exactly the comparable placements. Otherwise the maximizers
are exactly the similarly ordered placements.
\item If $a_d\ge b_1$ or $b_d\ge a_1$, every placement has the same
value. Otherwise the minimizers are exactly the oppositely ordered
placements.
\end{enumerate}
The same classifications hold for the joint strict upper event.
\end{theorem}

Thus containment can allow noncommuting maximizers. For example, in
dimension two let $A=\diag(4,2)$ and let $B=\diag(3,1)$.
All sufficiently small rotations of $B$ remain strictly below $A$,
although most fail to commute with it. At a right angle the difference
is indefinite.

For a standard Gaussian and ranks summing to at most $d$, the equality
theory of Gaussian correlation already gives all minimizers.
See Nakamura and Tsuji \cite[Theorem~1.3]{NT} and, for the symmetric
case, De, Nadimpalli and Servedio \cite{DNS} and Milman \cite{Milman}.
For these cylinders the criterion is the existence of a subspace
$E\subseteq\ker A$ with $E^\perp\subseteq\ker C$, equivalently $AC=0$.
Recent strengthenings of the product bound involve the Gaussian
measure of the Minkowski sum \cite{MNT,AG}. That term can itself
vary with orientation. Our classification includes overlapping ranks,
where the product bound cannot be attained, and maxima when neither
ellipsoid can contain the other.

\subsection{A crossing on the sphere}

We first consider the standard Gaussian. For $\theta$ uniform on the
unit sphere, put $x=\theta^\top A\theta$, $y=\theta^\top C\theta$.
Independence of radius and direction gives
\begin{equation}\label{eq:rad}
 p(C)=\E_\theta\,\psi(\max(x,y)),\qquad
 \psi(t)=\Prob\{\chi_d^2\le 1/t\}\quad(t>0),\qquad \psi(0)=1 .
\end{equation}
The derivative extends continuously and boundedly to zero and is
strictly negative on $(0,\infty)$, by the chi-square density.

\begin{lemma}\label{lem:cross}
Let $Q$ be real symmetric and indefinite. In any orthonormal basis
in which $Q$ is not diagonal there are two unit vectors with the same
absolute coordinates on which the quadratic form of $Q$ has opposite
strict signs.
\end{lemma}
\begin{proof}
Otherwise every coordinate reflection sends the open positive region
into the nonnegative region. No zero of an indefinite form is an
interior point of that latter region. At a kernel vector perturb along
a negative direction, and at any other zero use the nonzero gradient.
Thus each reflection preserves the positive region and likewise the
negative region. In particular it preserves the null cone.

Any quadratic form vanishing on this cone is a scalar multiple of the
original. To see this, use congruence coordinates in which the original
form is $\|s\|^2-\|t\|^2$, with both blocks present and a possible
kernel block $z$. Substitute arbitrary unit $s,t$ and arbitrary $z$.
Varying $z$ and changing the signs of $s,t$ separately kills the
kernel block and all cross terms. The two remaining quadratic forms
are constant on their unit spheres with opposite constants.
For a reflection the multiple is positive and its square equals one.
Invariance under all coordinate reflections makes $Q$ diagonal.
\end{proof}

\begin{lemma}\label{lem:strict}
If $A-C$ is indefinite and $A,C$ do not commute, then
$d p_C(H(C))>0$.
\end{lemma}
\begin{proof}
The tie set $x=y$ has surface measure zero, since the zero set of a
nonzero quadratic polynomial has Lebesgue measure zero and is a cone.
The bounded derivative in \eqref{eq:rad} justifies differentiation by
dominated convergence. In the basis diagonalizing $C$ and $D$ from
Lemma~\ref{lem:ascent},
\[
 d p_C(H)=\E_\theta\big[\psi'(y)\one_{\{x<y\}}\theta^\top H\theta\big].
\]
For fixed absolute coordinates this is the centered-product
calculation \eqref{eq:cov}, with
$V=\theta^\top H\theta$ and the nondecreasing function
$w\mapsto \psi'(y)\one_{\{\theta^\top D\theta+w<y\}}$.
Since $A-C$ is not diagonal in this basis, Lemma~\ref{lem:cross}
gives a pair of signs strictly straddling the jump. At this pair $y>0$.
The two strict inequalities persist on an open set of directions,
which has positive spherical probability. The average is strictly
positive.
\end{proof}

\subsection{Resolving the commuting cases}

\begin{lemma}\label{lem:swap}
Suppose $A,C$ are diagonal, $A-C$ is indefinite and
$a_i>a_j$, $c_i<c_j$. Exchanging $c_i,c_j$ strictly increases $p$.
If instead $a_i>a_j$, $c_i>c_j$, the exchange strictly decreases $p$.
\end{lemma}
\begin{proof}
In the first case fix the other squared coordinates and write $r>s>0$
for the two values assigned to $i,j$. Write $x_+>x_-$ and $y_+>y_-$
for the corresponding possible scores. Conditional on the unordered
pair, the old pairing is $(x_+,y_-),(x_-,y_+)$ with equal probabilities.
The new pairing matches the two larger values. For the function
$\psi(\max(x,y))$ the gain in the sum of the two values is the integral
of $-\psi'$ over the overlap of $[x_-,x_+]$ and $[y_-,y_+]$.
This follows by writing the function as the integral of joint lower
indicators against $-\psi'$.

There is strict overlap on a set of positive probability. Write
$p_i=a_i-c_i>p_j=a_j-c_j$ and let $z$ be the remaining contribution
to $x-y$. We need
\[
 z+p_i r+p_j s>0>z+p_i s+p_j r .
\]
If $p_i>0>p_j$, take $s$ and the other squares small compared
with $r$. If both coefficients are nonnegative, some other coefficient
is negative by indefiniteness. Vary that square to place zero strictly
between the displayed values. The nonpositive case is symmetric.
Small positive perturbations and a common normalization give a
relatively open set on the sphere.

In the second case the exchange creates a strict inversion and keeps
the difference indefinite. Indeed the new larger difference dominates
both old differences in the pair, and the new smaller one is below
both. Applying the first case to the exchanged placement proves the
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:eq}]
For a comparable placement the intersection has probability equal to
the smaller marginal. For an indefinite difference, directions in
which either form is strictly larger give, after radial scaling,
open sets in each event outside the other. The intersection is then
strictly below both marginals. Eigenvalue monotonicity and the aligned
placement show that comparability is possible exactly for comparable
lists. This settles the first alternative for the maximum.

If the spectral intervals are ordered as in part 2, every placement is
comparable in the same direction. When neither spectral inequality
in part 2 holds, the reverse placement has indefinite difference,
by the extreme entries. Its probability is strictly below both
marginals. Every minimizer then has indefinite difference, as does
every maximizer when comparability is impossible.
Lemma~\ref{lem:strict} excludes all
noncommuting placements in these cases. Lemma~\ref{lem:swap} excludes
any strict inversion at the maximum and any strictly increasing pair
at the minimum. Ties can be ordered within their blocks. Theorem~\ref{th:path}
gives sufficiency.

Finally, for any comparison with the ordered endpoint the difference
of conditional probabilities on each fixed sphere has the same weak
sign. Strict Gaussian inequality implies strict inequality on a set of
radii of positive Gaussian radial measure. Outside at most two positive
radii the conditional probabilities are continuous in radius, by
dominated convergence. Indeed equality with a threshold on a set of
positive spherical measure requires a scalar matrix. Thus every strict
gap holds on some open interval, which any radial law in the theorem
charges. For comparable placements and for ordered ties the equalities
hold directly. Fixed marginals transfer the result to the upper event.
\end{proof}

The nonzero and positive-threshold assumptions avoid trivial cases.
A zero form gives a placement-independent event. At a nonpositive
threshold for a nonzero positive semidefinite form only an atom at
the origin can contribute positive mass to that lower event.
A single sphere need not satisfy the equality classification, since
both thresholds can lie above the entire range of scores.

\section{Two geometric consequences}

\paragraph{Volume and mean support.}
Use a uniform vector in a ball and let the radius increase. The
comparison along the same path holds for Lebesgue volumes of the
intersections, by multiplying by the volume of the ball before taking
the limit. If both forms are positive definite and both thresholds
positive, parts 1 and 2 of Theorem~\ref{th:eq} classify all maximizers
and minimizers of the volume of the ellipsoid intersection. Indeed,
polar integration replaces $\psi(t)$ in
\eqref{eq:rad} by $\mathrm{vol}(B_2^d)t^{-d/2}$ on a compact interval
away from zero. The crossing and swap proofs apply without change.

For nonzero positive semidefinite $A,C$ let $K_C$ be the convex hull of the
union of $A^{1/2}B_2^d$ and $C^{1/2}B_2^d$, where $B_2^d$ is the
Euclidean unit ball. Its support function is
\[
 h_{K_C}(g)=\sqrt{\max(g^\top A g,g^\top Cg)} .
\]
Theorem~\ref{th:path} at equal thresholds shows that this support
in a standard Gaussian direction decreases in stochastic order along
the path. Its expectation is a fixed multiple of the mean width.
Hence the minimum and maximum mean widths have exactly the
placements in parts 1 and 2, respectively, of Theorem~\ref{th:eq}
for the original spectra. Indeed, away from an attaining placement
the corresponding Gaussian probability inequality is strict at every
positive common threshold. Integrating the tail of the support then
gives the strict expectation inequality.

\paragraph{An example with intermediate rank.}
In dimension $2r$, fix an $r$-plane $E$ and let $L$ be a uniform
random $r$-plane. Write $P_E,P_L$ for the orthogonal projections.
For any $r$-plane $F$, consider
\[
 X=\tr(P_E P_L),\qquad Y=\tr(P_F P_L).
\]
These variables measure the sums of squared cosines of the principal
angles to $L$. Let $G$ denote their common distribution function.
There is a continuous path of planes from $E^\perp$ through the
prescribed $F$ to $E$ along which the joint distribution function
increases pointwise from
\[
 \max\{0,G(u)+G(v)-1\}\quad\text{to}\quad\min\{G(u),G(v)\}.
\]
Indeed, the endpoint variables are $r-X$ and $X$, respectively.
The endpoint formulas follow from nesting upper and lower intervals
on the real line, and Theorem~\ref{th:path} gives the common path.
For $r\ge2$ this measurement uses a projection of rank and corank
at least two.

\paragraph{Scope and verification.}
The path orders probabilities and expectations. It need not order
individual samples, and the smooth quantitative estimate alone gives
no strict bound for an indicator. The proof of the nonsmooth
classification uses the separate crossing argument. The accompanying
Lean files verify the finite covariance inequality in \eqref{eq:cov},
the real sign average and its second moment, including the strict
positivity criterion for a strictly increasing response. The theorem
\texttt{Ellipsoid.sign\_direction} treats fixed coefficients.
With Lean 4.34.1 and the pinned mathlib dependencies, run
\texttt{lake build} in \texttt{anc/}. Invariance, differentiation,
complex phases, the path and the extremizer classification are proved
in the text.

\paragraph{Use of artificial intelligence.}
OpenAI Codex (GPT-6) was used for mathematical investigation,
literature searches, drafting, proof checks and preparation of the
formal supplement. The text is primarily AI-generated.

\end{document}